\documentclass[11pt,a4paper]{article}
\usepackage[left=27mm,right=27mm,top=26mm,bottom=26mm,headheight=15pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,xcolor}
\usepackage[unicode,bookmarksnumbered,bookmarksopen=false]{hyperref}
\hypersetup{pdftitle={A Negative Answer to a Question of Kurdyka, Mostowski, and Parusi\'nski on the \L{}ojasiewicz Gradient Exponent},pdfauthor={Jianxiang Li},colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black}
\allowdisplaybreaks
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}

\title{\bfseries A Negative Answer to a Question of\\[2pt] Kurdyka, Mostowski, and Parusi\'nski\\[2pt] on the \L{}ojasiewicz Gradient Exponent}
\author{Jianxiang Li}
\date{}

\begin{document}
\maketitle
\thispagestyle{plain}

\begin{abstract}
\noindent
Kurdyka, Mostowski, and Parusi\'nski asked whether the largest characteristic exponent of a real analytic function always attains the upper bound $(1-\rho)^{-1}$, where $\rho$ is the optimal \L{}ojasiewicz gradient exponent. When the origin is an isolated zero, equality follows from a theorem of Gwo\'zdziewicz. We show that equality can fail even for nonnegative polynomials in two variables. We construct a family of such polynomials with the same zero set $y=0$ and the same single characteristic exponent $4$ at the origin. Along this family, $\rho$ tends to $1$, so the gap between the upper bound and the largest characteristic exponent can be arbitrarily large.
\end{abstract}

\section{Problem and results}

In Remark 4.4 of their proof of Thom's gradient conjecture, the authors asked whether the optimal \L{}ojasiewicz gradient exponent is always determined by the largest characteristic exponent through the formula below.

Let $f$ be real analytic near the origin in $\R^n$, with $f(0)=0$, $\nabla f(0)=0$, and $f$ not identically zero near the origin. The optimal \L{}ojasiewicz gradient exponent is the smallest exponent $\rho_f$ for which there are constants $c>0$ and $r>0$ such that
\[
 \norm{\nabla f(z)}\ge c\abs{f(z)}^{\rho_f}
\]
for every $z$ with $0<\norm{z}<r$ and $0<\abs{f(z)}<1$. For $0<\abs{f(z)}<1$, a smaller exponent gives a stronger lower bound. The \L{}ojasiewicz gradient inequality guarantees an admissible exponent below $1$. The infimum of the admissible exponents is attained~\cite[{(1.1) and Remark 4.4}]{KMP2000}.

For a nonzero point $z\in\R^n$, write $r=\norm{z}$. The unit vector from the origin to $z$ is $z/r$. The radial derivative of $f$ is $\partial_r f=(z/r)\cdot\nabla f$, and the tangential gradient is $\nabla'f=\nabla f-(\partial_r f)z/r$, which is orthogonal to the radial direction. Fix $\eps>0$ and set
\[
 W^\eps=\{z:\ f(z)\ne0,\ \eps\norm{\nabla'f(z)}\le\abs{\partial_r f(z)}\}.
\]
At points of $W^\eps$, consider the radial ratio
\[
 \frac{r\partial_r f(z)}{f(z)}=\frac{z\cdot\nabla f(z)}{f(z)}.
\]
Let $L_\eps$ be the set of finite limits of this ratio along sequences in $W^\eps$ tending to the origin, and let $L(f)=\bigcup_{\eps>0}L_\eps$. Kurdyka, Mostowski, and Parusi\'nski (KMP) proved that $L(f)$ is a finite set of positive rational numbers and that $L_\eps=L(f)$ for sufficiently small $\eps$~\cite[Proposition~4.2 and its proof]{KMP2000}.

The set $L(f)$ is nonempty. Indeed, let $P_m$ be the first nonzero homogeneous term of $f$ at the origin, with $m\ge2$, and choose a unit vector $u$ with $P_m(u)\ne0$. Along $tu$ as $t\to0^+$, we have $t\partial_r f(tu)/f(tu)\to m$ and $t\norm{\nabla f(tu)}/\abs{f(tu)}$ is bounded. Thus $tu\in W^\eps$ for some fixed $\eps>0$ and all sufficiently small $t>0$, so $m\in L(f)$.

By Lemma~4.1 and Proposition~4.2 of KMP, every $\ell\in L(f)$ satisfies $\ell\le(1-\rho_f)^{-1}$~\cite[Lemma~4.1, Proposition~4.2, and Remark~4.4]{KMP2000}. Since $L(f)$ is finite and nonempty, the largest characteristic exponent attains this upper bound if and only if
\[
 \rho_f=\max_{\ell\in L(f)}\frac{\ell-1}{\ell}.
\]
We give a negative answer by constructing an explicit family of nonnegative polynomials in two variables.

For every even $q\ge4$, set
\begin{equation}\label{eq:Fq}
 F_q(x,y)=y^2\left[\left(y-\tfrac43x^q\right)^2+\tfrac29x^{2q}+x^{q-2}y^2\right].
\end{equation}

\begin{theorem}\label{thm:main}
For every even $q\ge4$, the polynomial $F_q$ is real analytic at the origin, satisfies $F_q(0)=0$ and $\nabla F_q(0)=0$, and is not identically zero near the origin. It is nonnegative and its zero set is exactly the line $y=0$. At the origin,
\[
 L(F_q)=\{4\},\qquad \rho_{F_q}=1-\frac1{2q}.
\]
In particular,
\[
 (1-\rho_{F_q})^{-1}-\max L(F_q)=2q-4\longrightarrow\infty
 \qquad(q\to\infty).
\]
Thus the question of Kurdyka, Mostowski, and Parusi\'nski has a negative answer.
\end{theorem}

\begin{corollary}\label{cor:main}
For every integer $N\ge4$ and every $\eta>0$, there exists an even integer $q\ge4$ such that $F_q$ has the same zero set and the same characteristic exponents as $y^4$, has the same Taylor polynomial of order $N$ at the origin as $y^4$, and satisfies
\[
 1-\eta<\rho_{F_q}<1.
\]
\end{corollary}

The proof of Theorem~\ref{thm:main} is given in Section~\ref{sec:proof}. Section~\ref{sec:isolated} discusses the isolated-zero case, compares the construction with the literature, and proves Corollary~\ref{cor:main}.

\section{Proof of Theorem \ref{thm:main}}\label{sec:proof}

Fix an even integer $q\ge4$ and write $F=F_q$. Since $F$ is a polynomial, it is real analytic at the origin, with $F(0)=0$ and $\nabla F(0)=0$, and it is not identically zero. Since $q-2$ is even, the third term in the bracket of \eqref{eq:Fq} is nonnegative. Thus $F\ge0$. The first two terms in the bracket vanish simultaneously only at the origin, so the zero set of $F$ is exactly the line $y=0$.

The factor $y^2$ fixes the zero set. The key to separating the two exponents is the last term inside the brackets defining $F$. After multiplication by the prefactor $y^2$, this term becomes $x^{q-2}y^4$. Along $y=x^q$ with $x>0$, it contributes $4x^{4q-2}$ to $\partial_y F$, while the other contributions to $\partial_y F$ cancel. As we show below, this curve determines the optimal gradient exponent. Along the same curve, however, $r\norm{\nabla F}/F$ tends to infinity. We will see that this ratio must remain bounded along any sequence that yields a characteristic exponent.

Below, $A\lesssim B$ or $B\gtrsim A$ means that $A\le CB$ near the origin, where $C>0$ may depend on $q$. If $A\lesssim B$ and $B\lesssim A$, we write $A\asymp B$. It suffices to consider points with $F>0$. Set
\[
 X=\abs{x},\qquad Y=\abs{y},\qquad T=Y+X^q,\qquad v=y-x^q.
\]
Since the quadratic form $(y-\tfrac43u)^2+\tfrac29u^2$ is positive definite, taking $u=x^q$ shows that the quantity in the bracket in \eqref{eq:Fq} is comparable to $T^2$. Differentiating with respect to $y$ and completing the square gives
\begin{equation}\label{eq:derivatives}
 F\asymp Y^2T^2,\qquad
 \partial_y F=4y\big(v^2+x^{q-2}y^2\big).
\end{equation}
Both terms in the parentheses are nonnegative. Far from the curve $y=x^q$ we use the first term to estimate the gradient; near the curve we use the second.

\subsection{The optimal gradient exponent}

Set $\rho_q=1-1/(2q)$. We first prove $\norm{\nabla F}\gtrsim F^{\rho_q}$. In the region $\abs{v}\ge T/10$, \eqref{eq:derivatives} gives
\begin{equation}\label{eq:outer}
 \abs{\partial_yF}\gtrsim YT^2
 \ge (YT)^{3/2}\asymp F^{3/4}.
\end{equation}
Here we used $Y\le T$. Since $\rho_q>3/4$, this gives the desired estimate when $F\le1$.

In the region $\abs{v}<T/10$, from
$\abs{Y-X^q}\le\abs{v}<(Y+X^q)/10$
we obtain $Y\asymp X^q$, and hence
\begin{equation}\label{eq:inner}
 F\asymp X^{4q},\qquad
 \abs{\partial_yF}\ge4X^{q-2}Y^3\asymp X^{4q-2}\asymp F^{\rho_q}.
\end{equation}
To verify the optimality of the exponent, take $x>0$ and $y=x^q$. Direct differentiation gives
\[
 F(x,x^q)=\tfrac13x^{4q}+x^{5q-2},\qquad
 \partial_y F(x,x^q)=4x^{4q-2},\qquad
 \partial_x F(x,x^q)=\tfrac{4q}{3}x^{4q-1}+(q-2)x^{5q-3}.
\]
Therefore along this curve $\norm{\nabla F}\asymp F^{\rho_q}$. For any $\theta<\rho_q$, the ratio $\norm{\nabla F}/F^\theta$ tends to zero, so $\rho_F=\rho_q$.

\subsection{The characteristic exponents}

We first derive a necessary bound on the gradient along any sequence that yields a characteristic exponent. Let $\ell\in L(F)$. By definition, we can fix $\eps>0$ and take a sequence $z=(x,y)$ in $W^\eps$ tending to the origin such that $r\partial_r F/F\to\ell$. Since the radial component of the gradient and its component along the sphere are orthogonal, and the norm of the latter is at most $1/\eps$ times that of the former, along this sequence
\begin{equation}\label{eq:bounded}
 \frac{r\norm{\nabla F}}{F}
 \le\sqrt{1+\eps^{-2}}\,\frac{r\abs{\partial_r F}}{F}=O(1).
\end{equation}
This is the gradient-size estimate used in the characterization of characteristic exponents; compare the inclusion $W^\eps\subset V^\delta$ in \cite[Proposition~2.1(i)]{Henry2004}.

When $\abs{v}<T/10$, \eqref{eq:inner} gives
\[
 \frac{r\norm{\nabla F}}{F}
 \ge \frac{X\abs{\partial_yF}}{F}
 \gtrsim \frac{X\cdot X^{4q-2}}{X^{4q}}=X^{-1}.
\]
This lower bound tends to infinity, so by \eqref{eq:bounded}, the sequence eventually lies in the region $\abs{v}\ge T/10$. Then \eqref{eq:outer} gives
\[
 \frac{r\norm{\nabla F}}{F}
 \gtrsim\frac{rYT^2}{Y^2T^2}=\frac rY .
\]
Hence $X\le r=O(Y)$. Expanding \eqref{eq:Fq} gives
\[
 F=y^4-\tfrac83x^q y^3+2x^{2q}y^2+x^{q-2}y^4 .
\]
Since $X=O(Y)$, every monomial of total degree greater than four divided by $Y^4$ tends to zero. Therefore $F=y^4+o(Y^4)$. Applying $x\partial_x+y\partial_y$ to a monomial $x^a y^b$ yields the same monomial multiplied by its total degree $a+b$. Hence
\[
 \ell=\lim\frac{x\partial_xF+y\partial_yF}{F}
     =\lim\frac{4y^4+o(Y^4)}{y^4+o(Y^4)}=4.
\]
Along $x=0$, $y\ne0$, the gradient is $(0,4y^3)$, which is everywhere radial, and the radial ratio is identically four. Thus $L(F)=\{4\}$. This proves Theorem~\ref{thm:main}.

\section{Isolated zeros and comparison}\label{sec:isolated}

When the origin is an isolated zero of $f$, equality holds. Let $\nu$ denote the order of vanishing. Applying Lemmas~2.2 and~2.3 of Gwo\'zdziewicz to the pair $(\abs f,\norm{\cdot})$ on a sufficiently small closed ball centered at the origin gives a real analytic arc $\gamma$ in the set of spherical minimizers, tending to the origin, such that
\[
 b:=\frac{\nu(f\circ\gamma)}{\nu(\gamma)}
\]
equals the \L{}ojasiewicz exponent of $\abs f$ with respect to $\norm{z}$. By Gwo\'zdziewicz's Theorem~1.3, $b=(1-\rho_f)^{-1}$~\cite[Theorem~1.3 and Lemmas~2.2--2.3]{Gwozdziewicz1999}. Along this arc the gradient is radial, so
\[
 \frac{\gamma(t)\cdot\nabla f(\gamma(t))}{f(\gamma(t))}
 =\frac{t(f\circ\gamma)'(t)/(f\circ\gamma)(t)}
        {t\norm{\gamma(t)}'/\norm{\gamma(t)}}\longrightarrow b.
\]
Hence $b\in L(f)$.

A nonisolated zero alone does not explain the failure of equality in Theorem~\ref{thm:main}. Consider the example of Henry and Parusi\'nski~\cite[Example~6.2]{Henry2004}
\[
 h_t(x,y)=x^3+3txy^4+y^6,\qquad t>0,
\]
where $t$ is fixed. The origin is a nonisolated zero because $h_t(ay^2,y)=0$ whenever $a^3+3ta+1=0$, and this cubic has a real root. Henry and Parusi\'nski show that $L(h_t)=\{3\}$. We now check that equality holds in the KMP bound. With $B=x^2+ty^4$, we have $\abs{h_t}\le C_tB^{3/2}$ and $\partial_xh_t=3B$, so $\norm{\nabla h_t}\gtrsim_t\abs{h_t}^{2/3}$, and this exponent is sharp because $h_t(x,0)=x^3$ and $\nabla h_t(x,0)=(3x^2,0)$. Thus $\rho_{h_t}=2/3$ and $(1-\rho_{h_t})^{-1}=3$. For a description of the optimal gradient exponent in two real variables in terms of real polar branches, see~\cite[Section~4.2]{NPH2019}.

It remains to prove Corollary~\ref{cor:main}. From \eqref{eq:Fq},
\[
 F_q(x,y)-y^4=-\tfrac83x^qy^3+2x^{2q}y^2+x^{q-2}y^4.
\]
Every monomial on the right has total degree at least $q+2$. Hence, if $q+2>N$, the Taylor polynomials of $F_q$ and $y^4$ of order $N$ at the origin coincide. For $y^4$, one has $\nabla(y^4)=(0,4y^3)$, so $\norm{\nabla(y^4)}=4\abs{y^4}^{3/4}$; moreover $z\cdot\nabla(y^4)=4y^4$, so the radial ratio is identically $4$ on $W^\eps$ for every $\eps>0$, and it is attained on the $y$-axis. Hence $L(y^4)=\{4\}$. Now fix $N\ge4$ and $\eta>0$. Choose an even $q\ge4$ with $q+2>N$ and $2q>1/\eta$. By Theorem~\ref{thm:main}, $F_q$ has the same zero set and the same characteristic exponents as $y^4$, and
\[
 \rho_{F_q}=1-\frac1{2q}>1-\eta.
\]
Since $q$ is finite, $\rho_{F_q}<1$. This proves Corollary~\ref{cor:main}.

\section*{Formalization}

The two numbered results of this paper have been formalized in Lean~4, with results from the literature stated as explicit hypotheses where needed. The code is available at \url{https://github.com/tingyu-1205/descent-lean}.

\section*{Methodology and AI assistance}

This work was carried out primarily by AI systems under the direction of the author. AI systems discovered the main results, developed the proofs, searched the literature, prepared the manuscript, and formalized the results in Lean. The author guided the research, read the proofs, and fully understands every step.

\end{document}